\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[hmargin=1.04in,top=0.94in,bottom=1in]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{184D63}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,pdftitle={Height fluctuations around two magnetic defects in the six-vertex model},pdfauthor={Yan Ru Pei},pdfkeywords={six-vertex model, Gaussian free field, magnetic defects, reflection positivity, height fluctuations}}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\C}{\mathbb C}

\newcommand{\Z}{\mathbb Z}
\newcommand{\dd}{\mathrm d}
\newcommand{\Om}{\Omega}
\newcommand{\lap}{\Delta_{\!z}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\release}{\quad\textperiodcentered\quad{\normalsize\href{https://doi.org/10.5281/zenodo.25512251}{10.5281/zenodo.25512251}}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\title{\bfseries Height fluctuations around two magnetic defects\\in the six-vertex model}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA}
\date{December 2026\release}
\begin{document}
\maketitle
\begin{abstract}
A source and a sink in the six-vertex model force a nonzero height period around each of two points. We show when the fluctuations around these points are the same as in the unmarked plane. Take weights \(a=b=1\) and \(1\le c\le\sqrt 2\). Assume a common symmetric zero-slope plane limit in paired squares and weak convergence of its height on smooth neutral tests to a Gaussian free field. For defects on a common row or column at each scale, the height differential in the normalized marked law converges on smooth tests off the defects, jointly and with all moments, to the vacuum differential plus the difference of the two angular differentials divided by \(\pi\). For arbitrary separated positions we prove a weighted version, giving the same probability limit whenever the pair weight stays comparable to a row pair at the observation scale. Reflection and a two-copy switch control the cost of the defects. A second use of reflection rules out random logarithmic terms that local Gaussian integration by parts cannot detect. The proof needs no asymptotic formula for the pair weight.
\end{abstract}

\section{Two periods and a fluctuation law}

Put a source on one edge of the square lattice and a sink on another. With unit height steps a counterclockwise circuit around the source gains two units, and a circuit around the sink loses two. This determines the circulation of the limiting field. It leaves considerable freedom even among harmonic fields. In particular, a random multiple of the differential of \(\log|z-p|\) has zero circulation around \(p\). Our main question is whether any such extra fluctuation survives in the scaling limit.

\paragraph{The lattice law.}
Two arrows enter and two leave each ordinary vertex. The two cyclically alternating configurations have weight \(c\), the others weight one. Throughout,
\[
             1\le c\le\sqrt2,\qquad \Delta=1-c^2/2.
\]
Heights live on faces and rise by one to the left of an arrow. Use squares with an even number of vertices on each side and retain the dangling legs. Traverse the perimeter of the corresponding square of face centres in steps of two, from black through white to black, in either checkerboard colouring. Pair the two legs crossed in each step and require one incoming and one outgoing arrow. In an unmarked box this makes all black perimeter heights equal.

A positive mark at an edge midpoint splits the edge into two arrows pointing away from the midpoint. A negative mark has both pointing in. Each split has weight one. Write \(Z(S;F)\) for the sum of the weights times \(F\) with a fixed list \(S\) of marks, divided by the \emph{unmarked} partition sum. Write
\[
 C(e,f)=Z(+e,-f;1),\qquad
 \E_{e,f} F=Z(+e,-f;F)/C(e,f).
\]
Here \(e,f\) can also denote the midpoints. We use \(\E_0\) for vacuum expectation. Plane quantities are limits as the boundary recedes, always taken before scaling.

\paragraph{Vacuum assumptions.}
We assume the following two statements for the fixed weight \(c\).
\begin{enumerate}
\item[(P)] In all the paired square exhaustions above the vacuum arrows have the same local weak limit, a translation and square-symmetry invariant zero-slope plane law.
\item[(G)] Scale distances by \(1/R\) and extend the face heights as a piecewise constant function \(H_R\). For every real \(g\in C_c^\infty(\C)\) of integral zero, \(H_R(g)=\int H_R g\) converges in law to \(\Gamma(g)\), where \(\Gamma\) is a centred Gaussian free field modulo constants with covariance
\begin{equation}\label{kernel}
 K(g,h)=-s^2\iint g(z)\log|z-w|\,h(w)\,\dd^2z\,\dd^2w,\qquad s^2>0 .
\end{equation}
\end{enumerate}
We call such densities neutral. Joint convergence follows by linearity. Only weak convergence of these vacuum observations is assumed. In particular the hypotheses involve no punctures.

Write \(\omega_R\) for the distributional height differential on the punctured plane, computed from local lifts. It integrates against smooth vector fields by pairing the signed left normal to each oriented edge with the field along its scaled length. Use the two half-edges separately at a mark. Put
\[
 V_{p,q}=\frac1\pi\dd\arg\frac{z-p}{z-q},\qquad
 B(t)= C(e_0,e_{d(t)}),
\]
where \(e_j\) are vertical edges in one horizontal row at abscissas \(j\), and \(d(t)\) is the largest positive odd integer at most \(t\), with minimum value one.

\begin{theorem}\label{main}
Under {\rm(P)} and {\rm(G)}, the marked plane sums for fixed neutral lists of distinct marks and local arrow tests exist. We have \(B(t)>0\) and
\begin{equation}\label{double}
 \inf_{t\ge1} B(2t)/B(t)>0,\qquad
 \limsup_{t\to\infty}\frac{-\log B(t)}{\log t}\le1 .
\end{equation}
Let \(e/R\to p\), \(f/R\to q\), \(p\ne q\). Either edge orientation is allowed at each site. Let \(F\) be a bounded continuous function or a polynomial of finitely many evaluations of a one-form on real smooth compactly supported vector tests in \(\Om=\C\setminus\{p,q\}\). Then
\begin{equation}\label{weighted}
 \frac{Z(+e,-f;F(\omega_R))}{B(R)}
 -\frac{C(e,f)}{B(R)}\,\E F(\dd\Gamma+V_{p,q})\longrightarrow0 .
\end{equation}
The ratios \(C(e,f)/B(R)\) are bounded. If their lower limit is positive, the differential under \(\E_{e,f}\) converges on these tests to \(\dd\Gamma+V_{p,q}\), jointly in law and with all moments. This holds in particular when the two midpoints lie on a common row or column at each scale.
\end{theorem}

For instance, for a real vector test \(v\) in the probability statement the limiting characteristic function at frequency one is
\[
 \exp\!\left(i\langle V_{p,q},v\rangle-\tfrac12 K(\operatorname{div}v,\operatorname{div}v)\right).
\]
The theorem leaves the absolute size of \(B(R)\) undetermined. For oblique separations a small relative mass in \eqref{weighted} matters, since the error is measured in row units. All observations in the theorem keep positive macroscopic distance from both punctures.

\paragraph{Relation to earlier work.}
Dub\'edat describes precisely these split edges as magnetic operators in the six-vertex model \cite[\S5]{Dub}. His height steps are \(\pi/2\) and the charges are \(\pm1/2\). Multiplying his free-field mean for a pair \cite[\S3]{Dub} by \(2/\pi\) gives a primitive of \(V_{p,q}\). The question here is how to deduce the law with these insertions from convergence without them. In nearby tiling models Ciucu obtains superpositions of helicoids for mean surfaces around holes \cite[Theorem 5.1]{Ciucu}, and Dub\'edat discusses mixed monomer and electric correlations by dimer surgery \cite[\S8, p.~92]{Dim}.

For the vacuum, Duminil-Copin, Kozlowski, Lammers and Manolescu construct a plane measure and prove Gaussian convergence for \(-1\le\Delta\le-1/2\) \cite[Theorems 2.2 and 2.8]{DKLM}. The latter interval is disjoint from ours. An OpenAI preprint \cite[\S1]{OAI} states a Gaussian limit for finite-energy tests in a balanced torus exhaustion over a wider range. Its multiplier would give \(s^2=1/(\pi\arccos\Delta)\) with our steps. Using that result would also require identifying its law with the paired limit. We keep (P) and (G) explicit throughout. In particular, at square ice \(c=1\) the theorem is an implication from those assumptions.

\paragraph{How the argument works.}
Two perpendicular reflections suffice to separate a local test from both marks. A switch between two copies bounds the cost of this operation by products of pair weights. A reflected pair can be closer than the original pair, and there is no a priori reason why its weight should be comparable. We first work at scales where comparison holds. A nonzero angular mean at these scales lets us use a subtraction in a reflected norm to prove comparison at all scales.

The same reflections transfer Gaussian integration by parts to the punctured plane. This identity initially holds only when one test is a Laplacian. Its possible errors on general tests reduce to logarithms at the two punctures. Annulus averages detect their coefficients. Positivity at an exact mirror pair forces the coefficients to vanish, and one last reflection transfers that conclusion to general pairs of comparable weight.

\section{Switching and vacuum moments}

\subsection{One loop and two copies}

The single-copy description below is a paired-box form of the switching rule in Ryan \cite[(42)]{Ryan}. For two copies we use the local pairing principle of McQuillan \cite[\S3.2]{McQ} and the squared-weight six-vertex construction of Cai, Liu and Lu \cite[proof of Lemma 4.2 and Appendix]{CLL}. We give the details because we also use the switch in sums with a height observable.

At each ordinary vertex connect the four legs in pairs. Give each of the two turn patterns weight \(c/2\) and the crossing weight \(1-c/2\). Require arrows to run along the strands. Both turns work at an alternator. Elsewhere one turn and the crossing work. Summing recovers the vertex weights. The boundary pairings close the paths. In the vacuum each loop has two orientation choices, independent of the other loops.

A loop cut at marks has one admissible orientation of its pieces if the signs alternate cyclically, and none otherwise. Thus \(Z(S;1)\le 1\), and \(2C(e,f)\) is the probability of a common loop. The absolute vacuum expectation of a product of two signed arrows is at most \(2C(e,f)\). Moving a mark to an incident edge, avoiding the other mark, changes a pair weight by at most a constant factor in either direction. Indeed, if that edge is on a different loop, change the pairing at the common vertex to merge the loops. There are at most three preimages, the change of the loop factor is bounded and all three local weights are positive. The same operation gives a uniform positive lower bound for the connection probability of incident edges.

\begin{lemma}[Switching]\label{switch}
With \(k\) sources and \(k\) sinks, \(Z(S;1)\) is at most the permanent of the matrix of their opposite-pair weights. In the switch extracting one pair, the sum over the two copies of any fixed linear combination of arrow variables is preserved.
\end{lemma}
\begin{proof}
Give two copies disjoint mark lists. At each marked midpoint regard the edge in the copy without the mark as two coherently oriented halves. Colour legs by agreement or disagreement. At an ordinary vertex each colour separately balances in the orientation of the first copy, by adding and subtracting the ice equations. Pair legs within colours. With only one colour present, the two vertex weights have the same value. Expand their product as above with \(c\) replaced by \(c^2\). Here \(1-c^2/2\ge0\) is essential. With two legs of each colour, pair like colours and keep the product weight. Reversing just one colour in both copies then interchanges the two local states, possibly followed by simultaneous reversal. Both operations preserve the weight. Paired boundary legs always have the same colour.

At each marked midpoint just one half disagrees. The disagreement paths therefore match the marks. Start with all marks in the first copy and follow the path from a specified plus. It ends at a minus. Swap arrows between the two copies along this path. This transfers both marks to the second copy without changing their signs or the pairing data. The sum of the two arrows on each leg stays fixed. Following the same path in reverse recovers the initial configuration, including at a vertex visited twice. For each possible partner discard the path restriction on the image and sum. Dividing by the two vacuum sums gives the bound by the sum of the extracted pair weight times the remaining weight. Iteration gives the permanent.
\end{proof}

\subsection{Turning weak convergence into moment convergence}

\begin{lemma}\label{tails}
For each smooth compactly supported neutral \(g\), \(H_R(g)\) in the vacuum has uniformly bounded exponential moments of some positive order as \(R\to\infty\). Joint moments converge as in (G). The moment conclusion also holds for tests converging smoothly on a fixed compact support.
\end{lemma}
\begin{proof}
Pin the common black perimeter height to zero and write each height as \(h_i=2n_i+p_i\) with fixed parity \(p_i\in\{0,1\}\). At a vertex whose opposite face pairs are \(i,i'\) and \(j,j'\), the weight is
\begin{equation}\label{weight}
 c\exp\!\left[-\tfrac12\log c\,
       (|h_i-h_{i'}|+|h_j-h_{j'}|)\right].
\end{equation}
In the integers \(n_i\) the constraints are integer difference inequalities and pinned values. Taking coordinatewise floor and ceiling of the midpoint of two configurations preserves them. Each diagonal joins faces of the same parity. Its two new integer differences are the floor and ceiling of the average difference, in some order. Convexity of absolute value and \(c\ge1\) imply that the product of the two weights can only increase.

We recall the discrete midpoint inequality of Klartag and Lehec \cite{KL} in the form of \cite[Theorem 3]{GRST}. If finitely supported nonnegative functions on \(\Z^n\) satisfy
\[
 f(x)g(y)\le u(\lfloor(x+y)/2\rfloor)v(\lceil(x+y)/2\rceil),
 \quad\text{then}\quad
 \Big(\sum f\Big)\Big(\sum g\Big)\le\Big(\sum u\Big)\Big(\sum v\Big).
\]
Here is a short entropy argument along the lines of \cite{GRST}. Sum one coordinate at a time, so it suffices to consider dimension one. Couple \(X,Y\) with laws proportional to \(f,g\) by their increasing quantiles on \((0,1)\), assuming positive sums. Denote the rounded midpoints by \(S,T\). Their entropies satisfy
\(\mathcal H(X)+\mathcal H(Y)\le\mathcal H(S)+\mathcal H(T)\).
Indeed each quantile partitions the unit interval into intervals of lengths equal to its atom masses. In any open interval a jump of either input gives a jump of at least one output. Two input jumps counted with multiplicity give jumps of both outputs, since \(X+Y\) increases by at least two. Thus the number of output partitions having no cut in \((u,u+t)\) is at most the corresponding input count. Integrating over \(0<u<1-t\) compares sums of \((\ell-t)_+\) over the two lists of lengths \(\ell\). Equal total lengths and piecewise linear convex approximation of \(\ell\log\ell\) give the entropy bound. Take expected logarithms of the pointwise inequality and use
\(\E\log u(S)+\mathcal H(S)\le\log\sum u\) and its analogue for \(T\).

Put \(Y=H_R(g)\), \(D=\|g\|_1\) and \(Q(t)=\Prob_0(Y\ge t)\). Rounding changes the midpoint pairing by at most \(D\). Apply the inequality to the two weights restricted to upper tails to obtain
\[
 Q(a)Q(b)\le Q((a+b)/2-D)^2 .
\]
This passes to the plane by (P), since at fixed scale the neutral pairing depends on finitely many arrows. Tightness gives \(L>0\) such that \(Q(-L)\ge3/4\), \(Q(L)\le1/4\) uniformly for large \(R\). With \(b_0=L\) and \(b_{j+1}=2b_j+L+2D\), induction gives
\(Q(b_j)\le(3/4)3^{-2^j}\) and \(b_j\le(2L+2D)2^j\). Applying this also to \(-Y\) gives the asserted tails. Uniform integrability gives moment convergence.

For the last assertion use the continuous linear maps \(g\mapsto H_R(g)\) to \(L^p\) of the common plane law, for each finite \(p\ge1\). Along every sequence tending to infinity these maps are pointwise bounded on the Fr\'echet space of smooth neutral tests supported in a fixed compact set. Uniform boundedness gives equicontinuity. In particular rounding a mirror position by a bounded number of lattice units preserves the limiting vacuum moments.
\end{proof}

\section{Plane limits and reflections}

\subsection{Filling around fixed marks}

\begin{lemma}\label{plane}
For a fixed finite neutral list of distinct marks, the sums with any bounded local arrow test have plane limits. The limits inherit the vacuum symmetries, with the marks transformed accordingly.
\end{lemma}
\begin{proof}
First, in the vacuum plane the oscillation on the perimeter of a square of radius \(r\), measured also from a fixed central face, is \(o(r)\) in probability. On a finite net, replace each point height by a smooth probability average in a ball of radius \(\epsilon r\). The deterministic error is \(O(\epsilon r+1)\) by the unit steps. Differences of these averages are tight by (G). Use the same Lipschitz bound between net points, then send the mesh of the net and \(\epsilon\) to zero.

Enclose the marks and the test in a fixed square of face centres. Outside this square the height is single-valued by neutrality. Fix the height of one black perimeter face at zero. There are only finitely many possible traces \(g\) on the square. Let \(g_0\) be zero on black and one on white. Given \(g\), the exterior has ordinary height weights with the outer black boundary at a common free value. Indeed the trace fixes all crossing arrows and separates the vertex factors.

The exterior laws are stochastically ordered in their traces. To see this, coordinatewise maximum and minimum preserve the Lipschitz constraints at fixed parities and the common outer height constraint. At each diagonal the sum of the two absolute differences cannot increase on sorting the two values at each end. Formula \eqref{weight} gives the finite Holley comparison. In particular the exterior for any occurring \(g\) lies between the exteriors for \(g_0-K_0\) and \(g_0+K_0\), with one fixed sufficiently large even \(K_0\). These last laws are translates in height of the exterior for \(g_0\).

In the vacuum, \(g_0\) up to an additive constant has probability bounded away from zero as the box grows. Indeed on a much larger fixed concentric square the oscillation is less than half its radius with positive limiting probability. Each such vacuum trace admits the inner flat trace up to an even shift. The cross distances exceed the required differences, and the outer data already have an ordinary filling. For compatible prescribed heights the minimum of prescribed value plus lattice distance gives a parity-preserving extension. There are finitely many outer traces up to shifts, and each valid filling has positive weight. Conditional resampling proves the assertion.

Consequently under the vacuum conditioned on \(g_0\), the probability of an absolute pinned height above \(r/3\) somewhere on the perimeter of radius \(r\) tends to zero, taking the outer box limsup first. Apply the two comparisons to the maximum and minimum to get the same conclusion at \(r/2\) for every \(g\), hence for their mixture in any normalized marked law. A trace with absolute heights at most \(r/2\) admits an ordinary filling. Opposite sides satisfy the Lipschitz condition by distance, while points on the same or adjacent sides have a shortest path along the perimeter. The error from incompatible traces in the vacuum-normalized sum tends to zero since \(Z(S;1)\le1\).

On compatible traces the marked sum is a vacuum expectation of the inner marked sum with the test, divided by the ordinary inner sum with the same boundary. Set this quotient to zero on incompatible traces. For fixed \(r\) it is a bounded function of finitely many perimeter arrows, so (P) gives a limit. Sending \(r\) to infinity proves the lemma, including the case of zero marked mass. The construction can use any translated or reflected enclosing squares.
\end{proof}

The comparison used here is the usual finite lattice inequality. For clarity, the implication from the pointwise comparison of weights to stochastic order also follows by summing the four-functions inequality of Ahlswede and Daykin \cite[Theorem 2]{GRST} on the product of the finite height chains. The one-coordinate inequality on a two-element chain follows by bounding the two diagonal products separately. The two cross products are bounded by the same ordered cross product and their product is bounded by the product of both ordered cross products. Their sum is thus at most the sum of the two ordered cross products. Induct on coordinates and represent a finite chain by its nested initial segments, extending weights by zero. Applying the inequality with the lower weight restricted to an increasing event and the upper weight unrestricted gives the claimed order.

\subsection{A reference pair on a row}

Let \(\theta\) reflect in a horizontal or vertical line through face centres, or in a diagonal through lattice vertices, and reverse all arrows. This exchanges charges and acts on local heights by pullback modulo constants. We work with real coefficients. Write \(\langle AB\rangle\) for the vacuum-normalized sum of insertions and tests. For data strictly on one side, the form \(\langle A\theta B\rangle\) is positive semidefinite, including for linear combinations carrying different marks.

Indeed, take symmetric paired squares and then use Lemma~\ref{plane}. At an axial seam the matching arrow bits give the identity matrix. On a diagonal through a vertex index the two legs on each side by outgoing signs, matching legs by reflection and reversing the second side. Ice requires equal sign sums. The two extreme blocks are \(1\), and the mixed block is
\(\left(\begin{smallmatrix}c&1\\1&c\end{smallmatrix}\right)\),
positive semidefinite since \(c\ge1\). At the ends, boundary pairs are interchanged or give identity matchings. The lines preserve the checkerboard, and tensoring these matrices gives the claimed positivity. In particular for data on opposite sides,
\begin{equation}\label{cs}
 |\langle AB\rangle|^2\le\langle A\theta A\rangle\langle B\theta B\rangle .
\end{equation}

Positivity of individual pair weights follows by the incident moves of Section~2. For odd \(d\ge3\), a vertical mirror displaced by one spacing from the bisector gives
\(B(d)^2\le B(d-2)B(d+2)\). Consecutive ratios cannot exceed one since the sequence is bounded. Thus \(B\) is nonincreasing. Moving a vertical mark by a column via an incident horizontal edge compares the row mass for every integer \(r\) with \(B(r)\) up to constant factors. For general midpoints at large distance \(D=\|e-f\|_\infty\),
\begin{equation}\label{upper}
 C(e,f)\le K_c B(D/2).
\end{equation}
Rotate so that the largest separation is horizontal, move both marks to vertical edges with bounded cost and reflect at the closest vertical face line to the bisector. Both mirror pairs have odd distance at least \(D-3\). All constants below may depend on \(c\) and on the fixed limiting geometry.

We will need the rough lower bound \(B(t)\gtrsim (1+t)^{-2}\), where \(\gtrsim\) denotes inequality up to a positive constant. Choose two smooth vacuum gradient tests on separated disks with nonzero limiting covariance, for instance averages of the horizontal derivative in two small horizontally separated disks. The covariance converges by Lemma~\ref{tails}. Each test is a linear combination of signed arrows with sum of absolute coefficients \(O(R)\), by integration along scaled edges. The common-loop estimate and \eqref{upper} bound the covariance by \(O(R^2 B(\delta R))\) for a fixed \(\delta>0\). Varying \(R\) proves the bound.

\section{From selected scales to all scales}

Call a sequence \(R\to\infty\) regular if for fixed \(A,K_0>0\) it satisfies
\begin{equation}\label{regular}
 B(\epsilon R)\le K_0\epsilon^{-A} B(R),\qquad 0<\epsilon\le1 .
\end{equation}
We first argue on any such sequence. We will obtain a doubling constant independent of \(A,K_0\).

\subsection{Separating a local test from two marks}

Take scaled midpoints \(p_R=e/R\to p\), \(q_R=f/R\to q\), with \(p\ne q\). For \(z\in\Om\) write \(t=\min(|z-p|,|z-q|)\). Choose a sufficiently small absolute \(\kappa>0\).

\begin{lemma}\label{local}
For a real arrow test \(F\) supported in the disk of centre \(z\) and radius \(\kappa t\), on a regular sequence and for sufficiently large \(R\),
\begin{equation}\label{cost}
 \frac{|Z(+e,-f;F)|}{B(R)}
 \le K_1\min(1,t)^{-A_1}(\E_0|F|^4)^{1/4}.
\end{equation}
The exponent is independent of \(F\). If \(\phi\) is smooth with compact support inside the disk and \(F=H_R(-\lap\phi)\) uses the local height there, then the left side tends to zero.
\end{lemma}
\begin{proof}
Choose a lattice normal from the four available directions within \(\pi/8\) of the line to \(p\). If the projection of \(q-z\) on the perpendicular has magnitude less than \(t/4\), its projection on the first normal has magnitude at least \(\sqrt{15}\,t/4\). Rotating the two normals by \(\pi/4\) then gives the required projections of both vectors with magnitudes at least \(t/4\). Otherwise keep the original normals.

Place the first mirror towards \(p\) between distances \(t/16\) and \(t/8\) from \(z\), staying at distance at least \(t/64\) from \(q\), then round to an allowed line. If both marks are removed from the side containing \(F\), apply \eqref{cs} once. The mark norm squared is a four-mark sum bounded by the permanent, and the test norm is a vacuum norm. Otherwise let \(P\) be the retained mark, \(Q\) the removed mark. Place the perpendicular mirror towards \(q\) in the same distance range. It separates both copies of \(F\) from \(P\) and its image. Two applications of \eqref{cs} give
\begin{equation}\label{twocuts}
 |Z(+e,-f;F)|^4 \le
 \langle Q\theta_1 Q\rangle^2
 \langle(P\theta_1P)\theta_2(P\theta_1P)\rangle
 \langle(F\theta_1 F)\theta_2(F\theta_1 F)\rangle .
\end{equation}
All reflected marks in each norm are separated by at least a constant times \(t\) in scaled coordinates, apart from the original separation in the one-mirror case. Use Lemma~\ref{switch}, \eqref{upper}, \eqref{regular} and vacuum H\"older to get \eqref{cost}.

For a Laplacian test, the vacuum covariance with its reflection tends to zero. Indeed
\begin{equation}\label{lapid}
 K(-\lap\phi,g)=2\pi s^2\int \phi g
\end{equation}
and the two supports are disjoint. In \eqref{twocuts} the four test disks have centres at the corners of a rectangle with sides at least \(t/9\) for large \(R\). A third mirror with normal bisecting the two directions separates one disk from the other three. The reflected norm of the isolated test tends to zero. The other norm stays bounded by the sixth moments of Lemma~\ref{tails}. This proves the last assertion.
\end{proof}

The reflected Laplacian argument is related to the vacuum reflection estimates of \cite[Theorem 4.15 and \S7.2]{DKLM}, the conditional-mean argument of \cite[(19)--(20)]{AD} and the use of a vanishing reflection norm for pinned Lipschitz heights in \cite[Proposition 4.9 and \S5]{Pins}. Here it is the permanent estimate for actual marks that pays for the reflections.

\subsection{The remaining harmonic freedom}

On the punctured plane the periods of \(\omega_R\) are \(+2,-2\). Subtract \(V_{p_R,q_R}\), which has exactly these periods. The difference has a single-valued distributional primitive \(X_R\) modulo constants. Locally subtract a continuous branch of the angular potential from a height lift, matching the two along paths. For a neutral test \(g\) compactly supported in \(\Om\), write \(X_R(g)\) for the resulting pairing, defined for all sufficiently large \(R\).

To compute it from local data, take a finite connected cover by small disks as in Lemma~\ref{local}, adding disks along connecting paths as necessary. Use a smooth partition of unity, then pass the integral of each piece up a spanning tree by subtracting a bump of that mass in the overlap and adding it to the parent. This writes \(g\) as a sum of neutral tests in individual disks. The operation is continuous and linear on tests of fixed compact support. Angular potentials have bounded oscillation on each such disk.

Equations \eqref{cost} and \eqref{upper}, Lemma~\ref{tails} and H\"older now bound every fixed absolute moment of \(X_R(g)\) in the positive measure divided by \(B(R)\). The same argument bounds moments of smooth differential tests by integration by parts. Differences on smoothly converging families tend to zero in every finite moment norm. Whenever \(C(e,f)/B(R)\) is bounded below, the same bounds hold in the probability law. We can pass to subsequential joint moment limits on a countable dense list of tests and extend by continuity over a compact exhaustion. Denote these limits by \(\E\) with variable \(X\).

For a smooth neutral profile \(g\) supported in the unit disk, set
\(g_{z,r}(u)=r^{-2}g((u-z)/r)\), \(r=\kappa t\).
For each finite \(m\ge1\) we have in any such probability limit
\begin{equation}\label{growth}
 \|X(g_{z,r})\|_m\le K_{m,g}\min(1,t)^{-A_1/m}.
\end{equation}
Apply \eqref{cost} to the absolute \(m\)-th power. The vacuum limit at each fixed \(z,r\) is independent of these parameters by Gaussian scaling of neutral tests. The potential oscillation bound is uniform as well. The order here is important. We take the lattice limit at each fixed profile before approaching a puncture.

\begin{lemma}\label{harm}
Let \(T\) be a continuous linear functional on smooth compactly supported neutral tests on \(\Om\). Suppose it vanishes on \(-\lap\phi\) in all the small disks above. If
\(|T(g_{z,\kappa t})|\le K_g\min(1,t)^{-\beta}\) with \(\beta<1\) and \(\beta\ge0\), then \(T\) is integration against
\[
             a_p\log|z-p|+a_q\log|z-q|
\]
modulo a constant.
\end{lemma}
\begin{proof}
Extend to arbitrary tests by subtracting the mass times one reference bump. A partition of unity on \(\phi\) gives distributional harmonicity on \(\Om\), hence a smooth harmonic representative. Apply the bound to the two derivatives of a radial probability bump. The mean value property bounds the gradient by \(O(t^{-1-\beta})\) at the punctures and \(O(t^{-1})\) at infinity. The complex derivative has at most simple poles and vanishes at infinity. Single-valuedness of the real function makes the residues real. Subtracting the corresponding logarithms leaves a constant.
\end{proof}

\subsection{A mean that forces doubling}

Take vertical marks at horizontal distance \(R\) on a fixed row, \(R\) integral, with limiting positions \(0,1\). Their weight is comparable to \(B(R)\) by incident moves. In a subsequential limit the mean of \(X\) vanishes on local Laplacians by Lemma~\ref{local}, since the local angular potential is harmonic. Use \eqref{growth} with \(m>A_1\) and Lemma~\ref{harm}. Ordinary reflection in the row, \emph{without} arrow reversal, preserves both marks and negates the pulled-back height and angular potential modulo constants. The mean is thus odd, whereas both possible logarithms are even. It vanishes. In particular every such regular sequence has the same limiting mean differential \(V_{0,1}\).

Let \(D_R\) stand for the pair insertion. Use the difference \(F\) of height averages against two small, equally shaped radial probability bumps at \(6i,5i\) in scaled coordinates. Reflect at height \(3\), with the usual reversal and lattice rounding. The vacuum mean of \(F\) is zero. Applying \eqref{cs} to \(D_R-C(e,f)\mathbf1\) and \(F\) gives
\begin{align}
 C(e,f)^2|\E_{e,f}F|^2
 &\le \big(\langle D_R\theta D_R\rangle-C(e,f)^2\big)\langle F\theta F\rangle \notag\\
 &\le K_c^2 B(2R)^2\langle F\theta F\rangle . \label{subtract}
\end{align}
The permanent contains the original pair times the reflected pair. This term cancels exactly. The other term connects each mark to its own reflection at distance \(6R+O(1)\), so \eqref{upper} applies. The vacuum factor stays bounded by Lemma~\ref{tails}. In the upper half-plane write \(U(z)=\pi^{-1}\arg(z/(z-1))\) with a continuous branch. Harmonic averaging gives the nonzero limiting mean \(U(6i)-U(5i)\).

It follows that eventually \(B(2R)\ge\eta B(R)\) on each regular sequence of integers, with \(\eta>0\) independent of its regularity constants. Only the threshold may depend on them. Fix \(M>\max(4,1/\eta)\). The sequence \(M^n B(2^n)\) has arbitrarily late records by the rough lower bound. The record scales satisfy \eqref{regular} by comparing to the preceding dyadic scales and using monotonicity, with \(K_0=M\), \(A=\log_2 M\). This also covers \(\epsilon 2^n<1\) by comparison to scale one. Every sufficiently late record is therefore followed by a record. Dyadic doubling follows, and monotonicity fills the gaps. In particular \eqref{regular} holds at all large scales.

Finally multiply the two centres, the radii and the mirror height by a fixed integer \(L\ge2\). The limiting vacuum bound is unchanged by scaling, while the absolute limiting mean is bounded below by a constant times \(1/L\), since \(|U(6Li)-U(5Li)|=\pi^{-1}(\arctan(1/(5L))-\arctan(1/(6L)))\). Equation \eqref{subtract} with the more distant mirror gives \(B(LR)\ge c_0 B(R)/L\) eventually, with \(c_0>0\) independent of \(L\). Iterating at fixed \(L\) and using monotonicity bounds the upper decay exponent by \(1-\log c_0/\log L\). Now let \(L\to\infty\). This proves \eqref{double}. It also proves the asserted axial comparison by rotation and incident moves followed by doubling.

\section{Gaussian integration by parts away from the punctures}

Fix a subsequence with \(C(e,f)/B(R)\) bounded below and a further joint moment limit as above. All scales are now regular. Thus \eqref{cost} and \eqref{growth} hold without a scale restriction. We allow arbitrary overlap between smooth test supports.

\begin{proposition}\label{ibp}
For \(g=-\lap\phi\), \(\phi\in C_c^\infty(\Om)\), and any smooth compactly supported neutral densities \(g_1,\ldots,g_n\) in \(\Om\),
\begin{equation}\label{ibpeq}
 \E\!\left[X(g)\prod_i X(g_i)\right]
 =\sum_i K(g,g_i)\,\E\!\left[\prod_{j\ne i} X(g_j)\right].
\end{equation}
\end{proposition}

\subsection{Bounds for the other factors}

In applying reflection to products we will encounter norms with four marks. Suppose these are separated in scaled coordinates and \(T\) is a neutral height average in a small disk away from them. It is a linear combination of arrows by choosing paths inside the disk. In the vacuum its mean is zero by reversal. Put all marks \(S\) in copy one and take an independent vacuum copy two. For \(m\ge1\), Jensen in copy two bounds \(Z(S;|T|^m)\) by the integral of \(|T_1+T_2|^m\) in the product measure, with the same vacuum denominators as before. Apply Lemma~\ref{switch} starting at a fixed source \(u\). Since the sum inside the absolute value is invariant, we obtain the upper bound
\[
 \sum_{v\ \mathrm{sink}}
 \int |T_1+T_2|^m\,
       \dd Z(S\setminus\{u,v\})_1\,\dd Z(\{u,v\})_2 ,
\]
where \(\dd Z\) denotes the positive measure with the indicated marks. Each term is \(O(B(R)^2)\) by \eqref{upper}, doubling and \eqref{cost} applied to each copy. We can subdivide a neutral test by the disk decomposition before using this argument. H\"older gives the same order for fixed products of such observables with bounded deterministic shifts. Everything here is first a finite-volume operation on finitely many arrows at fixed \(R\), so Lemma~\ref{plane} applies.

\subsection{Tests on one side of each mirror}

\begin{proof}[Proof of Proposition~\ref{ibp}]
First support \(\phi\) strictly inside a small disk from Lemma~\ref{local}. Choose the mirrors there, fixing their limiting positions. Call the open components cut out by the mirror lines chambers. Initially each of the other tests is neutral in a disk compactly contained in one chamber away from the marks. At finite scale consider the polynomial
\[
 X_R(g)\prod_i X_R(g_i)-
       \sum_i K(g,g_i)\prod_{j\ne i}X_R(g_j).
\]
On the active disk \(X_R(g)=H_R(g)\), since the local angular potential is harmonic. By \eqref{lapid}, factors supported across the first mirror from this disk have zero contraction with \(g\). Their whole product therefore factors out. Apply \eqref{cs}, putting that product with the removed marks. If a second cut is needed, the retained polynomial and its reflected copy occur together. The perpendicular second mirror separates off the same factors in both, and again all factors removed have zero contraction with their respective active test. Apply \eqref{cs} a second time.

The removed norms squared are bounded by \(O(B(R))\) for two marks and \(O(B(R)^2)\) for four, by the preceding bounds. With one cut the squared estimate has a four-mark factor. With two cuts the fourth-power estimate has a squared two-mark factor and one four-mark factor, as in \eqref{twocuts}. Thus after division by \(B(R)\) in the original expression it suffices to show that the final vacuum expectation tends to zero.

In that expectation the original chamber contributes
\[
 H_R(g)\prod_{i\in I}\big(H_R(g_i)-c_{i,R}\big)
 -\sum_{i\in I}K(g,g_i)
       \prod_{j\in I\setminus\{i\}}\big(H_R(g_j)-c_{j,R}\big),
\]
where \(I\) indexes the surviving original factors and the \(c_{i,R}\) are deterministic local angular pairings. The other factors are in reflected chambers, away from the support of \(\phi\). The angular pairings converge and Lemma~\ref{tails} gives the joint Gaussian moment limit, including the rounded reflections. Gaussian integration by parts now cancels the displayed terms. There are no other contractions with \(H_R(g)\) in the limit by \eqref{lapid}. This proves \eqref{ibpeq} in the chamber case.

\paragraph{Crossing a mirror.}
First decompose each test into neutral pieces on small disks without regard to the mirrors. In one such disk we approximate a smooth neutral density \(h\) by a sum of smooth neutral densities supported within single chambers. The approximation needs to converge both in \(K\)-norm and against a smooth local angular potential. Indeed for a neutral error \(u\) supported in the original disk, \eqref{cost} on that disk with its own choice of mirrors and Lemma~\ref{tails} give
\begin{equation}\label{approx}
 \limsup_{R\to\infty}\|X_R(u)\|_{L^m(\E_{e,f})}
 \le C_m\left(K(u,u)^{1/2}+\left|\int U_{p,q}\,u\right|\right)
\end{equation}
for each fixed \(u\), with a constant independent of the approximation. Here \(U_{p,q}\) is any primitive of \(V_{p,q}\) on the disk.

Cut \(h\) off smoothly within distance \(\delta\) of the mirrors and restore its total integral with an interior bump of coefficient \(O(\delta)\). The error tends to zero in the two stated senses by local integrability of the logarithm. The pieces in individual chambers may still have nonzero integrals. The chambers meeting the open disk form a connected adjacency graph across open line segments. Pass the excess masses along a spanning tree. For each adjacent pair subtract and add the same multiple of probability bumps supported in narrow collars on opposite sides of a common segment. Use identical smooth tangential densities on a short interior segment and normal densities tending to unit mass on the line. The difference tends to zero against smooth functions and in \(K\)-norm. In fact the two self energies and the mutual energy all tend to the same line integral, by domination by a constant plus \(|\log|s-t||\) in the tangential variables. The coefficients remain bounded. Each resulting neutral piece can be further decomposed inside its own chamber.

Use the chamber case at each fixed approximation and then \eqref{approx}, H\"older and covariance Cauchy--Schwarz to remove the errors. A partition of unity on \(\phi\) finishes the proof.
\end{proof}

\section{Eliminating the two logarithms}

Fix a monomial \(Y=\prod_i X(g_i)\), and write \(Y_i\) for the product with factor \(i\) omitted. Define the error functional on neutral tests by
\[
 T_Y(g)=\E[X(g)Y]-\sum_i K(g,g_i)\E Y_i .
\]
By Proposition~\ref{ibp} it vanishes on compactly supported Laplacians. Equation \eqref{growth} and H\"older bound the first term on scaled profiles with any sufficiently small positive growth exponent. Covariance Cauchy--Schwarz and scale invariance bound the rest. Lemma~\ref{harm} shows that \(T_Y\) is a linear combination of two logarithms. Put
\[
 L(g)=\left(\int g(z)\log|z-p|\,\dd^2z,\ 
             \int g(z)\log|z-q|\,\dd^2z\right)^{\!t}.
\]
Taking \(Y=X(h)\), symmetry gives a real symmetric matrix \(M\) such that
\begin{equation}\label{matrix}
          \E X(g)X(h)=K(g,h)+L(g)^t M L(h).
\end{equation}
Indeed the difference vanishes when either argument belongs to the kernel of \(L\), and the two coordinates are independent as the following tests show. These are raw second moments. We have not yet identified the mean for arbitrary pairs.

\subsection{Annuli and a test at infinity}

For \(a=p,q\), let \(u_{a,r}\) be a smooth radial probability bump obtained by scaling one fixed profile into \(r<|z-a|<2r\). For fixed small \(r_0\) put \(g_{a,r}=u_{a,r}-u_{a,r_0}\), \(0<r<r_0\). The mean value property at the other point gives
\[
 L(g_{a,r})=\log(r/r_0)\,\mathbf e_a,\qquad
 K(g_{a,r},g_{a,r})=O(1+|\log r|),
\]
the second estimate by scaling the two self integrals and bounding the cross integral as \(r\downarrow0\). Apply \eqref{matrix} to linear combinations of these tests. Dividing by \(\log^2(r/r_0)\) and using nonnegativity of the ordinary squared norm gives \(M\succeq0\).

Now take a small probability bump well to the right of both points and subtract it from its translate by \(D\) farther right. Denote the difference by \(h_D\). A single fixed vertical mirror separates both supports from the marks. Compute the height difference on the right half-plane, where a primitive of \(V_{p_R,q_R}\) is uniformly bounded up to constants. Apply \eqref{cs} with both marks on the left and \(X_R(h_D)^2\) on the right. The four-mark norm is \(O(B(R))\), by the permanent, with a constant independent of \(D\). The test norm is bounded by the square root of the ordinary vacuum fourth moment with the deterministic shift. Divide by the pair mass and take the lattice limit first at fixed \(D\). We get
\[
 \E X(h_D)^2\lesssim 1+K(h_D,h_D)=O(1+\log D).
\]
But \(L(h_D)=(\log D)(1,1)^t+O(1)\). Therefore \(M(1,1)^t=0\), and \(M\) is a nonnegative multiple of \((1,-1)^t(1,-1)\).

\subsection{A sign from the mirror}

Suppose first that the marks are exact images of one another across an axial lattice mirror. The reflected pair weights are comparable to \(B(R)\) by Section~4. Centre the annular tests on the actual scaled marks, taking \(r_0\) small enough that each annulus lies entirely on its own side. The test of \(X_R\) is measurable on that side by decomposition into neutral pieces on a punctured disk. Under reflection followed by reversal, the subtracted primitive transforms as a scalar modulo constants, since the signed pair and the angular differential are preserved. Reflection positivity for the positive insertion times the real annular test gives in the limit
\[
                0\le \E X(g_{p,r})X(g_{q,r}).
\]
The covariance \(K(g_{p,r},g_{q,r})\) is zero by harmonic averaging. Thus \(M_{pq}\ge0\), forcing \(M=0\).

It follows that \(\|X(g_{a,r})\|_2=O(\sqrt{1+|\log r|})\). In \(T_Y\) use ordinary Cauchy--Schwarz for the first term and covariance Cauchy--Schwarz for the others. The same square-root bound holds with a constant depending on \(Y\). A nonzero coefficient at \(a\) would give linear growth in \(|\log r|\). Both coefficients vanish. Thus \eqref{ibpeq} holds for every neutral \(g\). Recursion gives centred Gaussian moments, and Gaussian moment determinacy gives joint convergence for the mirror pairs.

\subsection{Removing the mirror restriction}

For any pair on the chosen subsequence take an axial mirror separating the marks with positive scaled margins. Put the insertion at one point \(a\) together with \(X_R(g_{a,r})^2\) on its side and the other insertion alone on the opposite side. Choose \(r_0\) so the test can be computed inside a punctured disk on its side. In the reflected norm the two marks now form an exact mirror pair. The angular potentials used for the original and reflected pairs differ on that disk by a smooth bounded function up to constants, since the singular terms at \(a\) agree.

After division by the square root of its reflected pair mass the first norm has upper limit \(O(1+|\log r|)\). Indeed apply ordinary Cauchy--Schwarz to the two squared tests under the mirror-pair probability law and use the Gaussian fourth moments just proved, taking \(R\to\infty\) before \(r\downarrow0\). The other norm is the square root of its reflected pair mass. Each reflected mass is \(O(B(R))\) and the original one is bounded below in row units. Hence \(\E X(g_{a,r})^2=O(1+|\log r|)\) at either point. The preceding argument for \(T_Y\) now proves the same Gaussian conclusion for this subsequence.

Finally, along any sequence take a subsequence on which \(C(e,f)/B(R)\) converges. A positive limit gives the result just proved after restoring the angular differential. At a zero limit, bounded functions give \eqref{weighted} directly. For polynomials use H\"older and the higher absolute moment bounds in row units from Section~4. Every subsequence thus has a further subsequence satisfying \eqref{weighted}. This proves Theorem~\ref{main}.

\paragraph{Scope.}
Circulation determines the angular term, while the annulus and mirror tests exclude additional logarithmic fluctuations. Neither part of the argument computes the probability cost of making the defects. The theorem deals with observables supported away from the punctures and makes no assertion about collisions or the value of an absolute height.

\paragraph{Use of AI.}
OpenAI Codex assisted with proof development, literature searches and manuscript preparation. Separate Codex runs checked the arguments. The author also checked the proofs personally.

\end{document}